\documentclass[11pt]{article}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,graphicx,enumitem,microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\R}{\mathbb{R}}
\newcommand{\T}{\mathcal{T}}
\newcommand{\tp}{^{\top}}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\area}{area}
\newcommand{\Gt}{\widetilde G}
\newcommand{\ft}{\tilde f}
\setlist{itemsep=2pt,topsep=4pt}

\title{A convex nonagon of area less than $0.243698$\\ that covers every arc of unit length}
\author{Junhui Choi\thanks{Independent researcher. The polygon, the proof, the certificate, the programs and the text were produced by the AI system Claude Opus 5.6 (Anthropic); see Section~\ref{sec:ai} for who did what. The certificate and the programs are available at \href{https://doi.org/10.5281/zenodo.25560179}{doi:10.5281/zenodo.25560179}.}}
\date{23 December 2026 \quad (version 2, not peer reviewed)}

\hypersetup{pdfauthor={Junhui Choi},pdftitle={A convex nonagon of area less than 0.243698 that covers every arc of unit length}}

\begin{document}
\maketitle

\begin{abstract}
\noindent
Let $\alpha$ be the infimum of the areas of convex sets in the plane that contain a congruent copy (reflections allowed) of every arc of length one. This is the convex version of Moser's worm problem. The paper gives an explicit convex nonagon with integer data and area less than $0.243697588774$, together with a computer-assisted proof that it has this covering property. Hence $\alpha<0.243698$. The smallest upper bound found in a literature search on 23 December 2026 was $0.243900$ (Correia, preprint, December 2026); the search for the nonagon started from Correia's hexagon. The proof follows the method of Keller with refinements by Gu and Correia: an arc that cannot be covered would produce a convex polygon whose shortest vertex path violates one of finitely many inequalities, and a finite tree of cases with $1\,129\,823$ leaves shows that this is impossible. Three programs, written in two separate sessions of the same AI model, check the certificate in exact integer arithmetic. The polygon, the proof, the programs and the text were produced by an AI system, Claude Opus 5.6, in a project initiated and directed by the author, who has no mathematical training beyond school level and has not checked the mathematical argument. The result has not been peer reviewed, and it has not been formalized in a proof assistant.
\end{abstract}

\section{Introduction}

In the 1960s Leo Moser asked for the least area of a plane region that contains a congruent copy of every arc of length one~\cite{Moser}. For convex regions the minimum is attained; this was shown by Laidacker and Poole in an unpublished manuscript, see~\cite{NPL,KPS}. Let $\alpha$ be this minimal area. As in~\cite{Keller}, a congruent copy may be reflected. The exact value of $\alpha$ is not known. Table~\ref{tab:bounds} lists the bounds that are relevant here.

\begin{table}[ht]
\centering
\begin{tabular}{@{}llll@{}}
\toprule
& bound & source & status \\ \midrule
lower & $0.232239$ & Khandhawit, Pagonakis, Sriswasdi 2013 \cite{KPS} & refereed \\
      & $0.239$ & Keller, September 2026 \cite{Keller} & preprint \\
      & $0.2397$ & Efe, October 2026 \cite{Efe} & preprint \\
      & $0.24$ & Ren, Zheng, December 2026 \cite{RenZheng} & preprint \\ \midrule
upper & $\pi/12=0.261799\ldots$ & Panraksa, Wichiramala 2021 \cite{PW} & refereed \\
      & $0.246332\ldots$ & Keller, September 2026 \cite{Keller} & preprint \\
      & $0.246134\ldots$ & Bijwe, December 2026 \cite{Bijwe} & repository \\
      & $0.245689\ldots$ & Neo.K, December 2026 \cite{AGPM} & repository \\
      & $0.2455$ & phainon-commits, December 2026 \cite{Phainon} & repository \\
      & $0.243900$ & Correia, December 2026 \cite{Correia} & preprint \\
      & $0.243697588774$ & this paper & preprint \\ \bottomrule
\end{tabular}
\caption{Bounds for $\alpha$ (reflections allowed). Keller states that the proofs in~\cite{Keller} are verified by the Lean kernel. The status ``repository'' means that the bound was announced in a GitHub repository. These bounds and the other preprints were not checked for this paper, with one exception: the hexagon of~\cite{Correia} was confirmed with a certificate of the kind described below, which is not included in the package.}
\label{tab:bounds}
\end{table}

\begin{theorem}\label{thm:main}
Let $K$ be the convex nonagon given by the nine inequalities $a_ix+b_iy\le c_i$ of Table~\ref{tab:K}. Every arc of length at most $1$ has a congruent copy, reflections allowed, that is contained in $K$. Consequently $\alpha\le\area(K)<0.243697588774$.
\end{theorem}

Here an arc is the image of a continuous curve of finite length; it may cross itself. If reflections are not allowed, the corresponding minimum is at least $\alpha$, and Theorem~\ref{thm:main} gives no upper bound for it. A preprint of Cutler~\cite{Cutler}, which was not checked for this paper, claims the lower bound $0.244450$ for that version. Together with the upper bound of~\cite{Correia} or with Theorem~\ref{thm:main} this would show that the two constants are different.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}rrrrl@{}}
\toprule
$i$ & $a_i$ & $b_i$ & $c_i$ & vertex $V_i$ (approximately) \\ \midrule
0 & 8105253091 & 5857036138 & 10099719019 & $(0.926538,\ 0.442185)$ \\
1 & $-3777221168$ & 9259190043 & 594530123 & $(0.743923,\ 0.367688)$ \\
2 & $-4191334247$ & 9079246512 & 220298634 & $(0.686745,\ 0.341292)$ \\
3 & $-4450421600$ & 8955096179 & 0 & $(0.253401,\ 0.125933)$ \\
4 & $-3997717587$ & $-9166147178$ & $-2167344040$ & $(0.313247,\ 0.099832)$ \\
5 & $-3421530218$ & $-9396442463$ & $-2009845846$ & $(0.372564,\ 0.078233)$ \\
6 & $-2837818210$ & $-9588888768$ & $-1807431469$ & $(0.621656,\ 0.004514)$ \\
7 & $-1748798451$ & $-9845897825$ & $-1131596229$ & $(0.647071,\ 0.000000)$ \\
8 & 0 & $-10000000000$ & 0 & $(1.246071,\ 0.000000)$ \\ \bottomrule
\end{tabular}
\caption{The nonagon $K$. The integers are exact and are also contained in the file \texttt{polygon.txt}. The point $V_i$ is the intersection of the lines $i$ and $i+1$ (indices modulo $9$).}
\label{tab:K}
\end{table}

\begin{figure}[ht]
\centering
\includegraphics[width=0.94\textwidth]{figure1.pdf}
\caption{The nonagon $K$ with four arcs of length one. The number is the smallest factor by which $K$ could be scaled so that the arc still fits (floating-point values, for illustration only). A factor above $1$ would contradict the theorem.}
\label{fig:K}
\end{figure}

\paragraph{Structure of the proof.} Sections~\ref{sec:K} and~\ref{sec:red} reduce the theorem to a statement about convex polygons and their shortest vertex paths. Sections~\ref{sec:contacts}--\ref{sec:leaf} derive inequalities that a polygon without a copy in $K$ would have to satisfy, and show that certain finite data (a \emph{leaf}) make these inequalities contradictory. Section~\ref{sec:tree} combines the leaves in a finite tree. Section~\ref{sec:format} describes the certificate file, and Section~\ref{sec:check} the programs that check it. Section~\ref{sec:prior} says which ideas come from earlier work. Section~\ref{sec:ai} describes the use of AI.

\section{The polygon and a criterion for placements}\label{sec:K}

Write $n_i=(a_i,b_i)$ and $h_i=c_i$, so that $K=\{x\in\R^2: n_i\cdot x\le h_i \text{ for } i=0,\dots,8\}$. The programs verify the following facts in exact arithmetic.

\begin{itemize}
\item[(S1)] (a) $\det(n_i,n_{i+1})>0$ for all $i$ modulo $9$. (b) The intersection $V_i$ of the lines $n_i\cdot x=h_i$ and $n_{i+1}\cdot x=h_{i+1}$ satisfies the other seven inequalities strictly. (c) No two of the normals $n_i$ are parallel. (d) Two of the points $V_i$ have distance at least $1$. (e) The shoelace formula for $V_0,\dots,V_8$ gives a number between $0.243697588773$ and $0.243697588774$.
\end{itemize}

By (b), $V_{i-1}$ and $V_i$ are extreme points of $K$ on the line $i$. A convex subset of a line has at most two extreme points, and if it has two, it is the segment between them. So the intersection of $K$ with the line $i$ is the segment $[V_{i-1},V_i]$, and the boundary of $K$ is the closed polygon $V_0V_1\cdots V_8$. A closed convex set in the plane that has a bounded boundary and is not the whole plane is bounded. Hence $K$ is a convex nonagon, (e) gives its area, and by (d) it contains a segment of length $1$.

A set $T=\{i,j,k\}$ of three sides is called a \emph{positive triple} if $\lambda_in_i+\lambda_jn_j+\lambda_kn_k=0$ for some positive numbers $\lambda_i,\lambda_j,\lambda_k$. By (c) these numbers are unique up to a common factor. Put $h_T=\lambda_ih_i+\lambda_jh_j+\lambda_kh_k$. The programs list all positive triples and verify $h_T>0$ for each of them. There are $15$. Let $\T$ be the set of all positive triples.

For a convex polygon $Q$ let $H(u)=\max_{x\in Q}u\cdot x$ be its support function. For $M\in O(2)$ and $T\in\T$ let
\[
\Phi_T(M)=\frac1{h_T}\sum_{i\in T}\lambda_i\,H(M\tp n_i).
\]

\begin{lemma}\label{lem:place}
Let $M\in O(2)$. If no translate of $MQ$ is contained in $K$, then there is a $T\in\T$ with $\Phi_T(M)>1$ and $\Phi_T(M)\ge\Phi_J(M)$ for all $J\in\T$.
\end{lemma}

\begin{proof}
The inclusion $MQ+t\subset K$ holds if and only if $n_i\cdot t\le h_i-H(M\tp n_i)$ for all $i$. By assumption these nine half-planes have no common point. By Helly's theorem some three of them have no common point. By Farkas' lemma there are numbers $\lambda\ge0$ on these three sides, not all zero, with $\sum\lambda_in_i=0$ and $\sum\lambda_i\,(h_i-H(M\tp n_i))<0$. By (c) none of the three numbers can vanish. So the three sides form a positive triple $T$, and $\Phi_T(M)>1$. A triple for which $\Phi_T(M)$ is largest has both properties.
\end{proof}

\section{Reduction to polygons and shortest vertex paths}\label{sec:red}

Suppose that some arc $\gamma$ of length at most $1$ has no congruent copy in $K$. The following lemmas replace $\gamma$ by a polygon in a normal position. Lemmas~\ref{lem:finite}--\ref{lem:normal} are taken from Keller~\cite{Keller}. Keller uses a reflection at the end of Lemma~\ref{lem:normal}; reversing the path instead is an idea of Gu~\cite{Gu}. Proofs are included for completeness.

\begin{lemma}\label{lem:finite}
There is a convex polygon $Q$ with at least three vertices that has no congruent copy in $K$ and whose vertices can be visited by a polygonal path of length at most $1$ with corners only at the vertices.
\end{lemma}

\begin{proof}
Parametrize $\gamma$ by $[0,1]$ and let $S_m=\{\gamma(k/2^m):0\le k\le 2^m\}$. If every $S_m$ had a congruent copy $M_mS_m+t_m\subset K$, a subsequence of $(M_m,t_m)$ would converge, because $O(2)$ and $K$ are compact. The limit would move a dense subset of $\gamma$, and hence $\gamma$, into $K$. So some $S=S_m$ has no copy in $K$. Put $Q=\conv S$. As $S\subset Q$, the set $Q$ has no copy in $K$ either. If $Q$ were a point or a segment, its length would be at most $1$, and $Q$ would have a copy in $K$ by (S1)(d). So $Q$ has at least three vertices. All of them lie on $\gamma$. Joining them in the order in which $\gamma$ first passes through them gives a path that is not longer than $\gamma$.
\end{proof}

Among all orderings of the vertices of $Q$ choose one, $W_1,\dots,W_N$, for which the path $W_1W_2\cdots W_N$ has the smallest length $\ell$. Then $\ell\le1$. Write $\rank(W_r)=r$. The reversed path is also a shortest one. No three vertices of $Q$ are collinear.

\begin{lemma}\label{lem:interval}
For every $r$ the set $\{W_1,\dots,W_r\}$ consists of consecutive vertices in the cyclic order of the boundary of $Q$.
\end{lemma}

\begin{proof}
Two edges $W_iW_{i+1}$ and $W_jW_{j+1}$ with $i+1<j$ do not meet. Otherwise they would cross in a point $X$ interior to both, because no three vertices are collinear. Replacing them by $W_iW_j$ and $W_{i+1}W_{j+1}$, and reversing the part of the path in between, gives another path through all vertices. It is shorter, since $|W_iW_j|<|W_iX|+|XW_j|$ and $|W_{i+1}W_{j+1}|<|W_{i+1}X|+|XW_{j+1}|$. This is a contradiction. Now suppose that $I=\{W_1,\dots,W_r\}$ does not consist of consecutive vertices. Then there are vertices $a,b,c,d$ in this cyclic order with $a,c\in I$ and $b,d\notin I$. The path $W_1\cdots W_r$ connects $a$ and $c$ inside $Q$, and $W_{r+1}\cdots W_N$ connects $b$ and $d$ inside $Q$. These two connected sets meet, because their end points alternate on the boundary of $Q$. So an edge of the first path meets an edge of the second path. These two edges have no common end point and are of the kind excluded above.
\end{proof}

\begin{lemma}\label{lem:normal}
After a congruence, and after reversing the path if necessary, the following holds. The polygon $Q$ lies in the half-plane $y\ge0$. It has an edge $[P_-,P_+]$ on the line $y=0$ with $P_-$ to the left of $P_+$. It has a vertex $P_0$ with maximal $y$-coordinate such that $\rank(P_-)<\rank(P_0)<\rank(P_+)$.
\end{lemma}

\begin{proof}
For a direction $\theta$ let $u_\theta=(\cos\theta,\sin\theta)$. Except for finitely many $\theta$ modulo $2\pi$, the maximum of $u_\theta\cdot x$ on $Q$ is attained at a single vertex $A(\theta)$, and the minimum at a single vertex $B(\theta)=A(\theta+\pi)$. The sign of $\rank A(\theta)-\rank B(\theta)$ is reversed when $\theta$ increases by $\pi$. So there is an exceptional direction $\theta_0$ at which this sign changes. Let $a,b$ be the values of $A,B$ on one side of $\theta_0$ and $a',b'$ the values on the other side, named so that $\rank a<\rank b$ and $\rank a'>\rank b'$. The points $a,a'$ span the face of $Q$ in direction $u_{\theta_0}$, and $b,b'$ span the face in direction $-u_{\theta_0}$. These faces are disjoint, because $Q$ has interior points. Consider the smallest of the four ranks. It does not belong to $a'$ or $b$. If it belongs to $a$, then $\rank a<\rank b'<\rank a'$, so $[a,a']$ is an edge, and we put $p=a$, $p'=a'$, $c=b'$. If it belongs to $b'$, then $\rank b'<\rank a<\rank b$, so $[b,b']$ is an edge, and we put $p=b'$, $p'=b$, $c=a$. In both cases $[p,p']$ is an edge, $c$ lies on the opposite parallel support line, and $\rank p<\rank c<\rank p'$. Move $Q$ so that this edge lies on $y=0$ and $Q$ lies in $y\ge0$, and put $P_0=c$. If $p$ is the left end point, the ranks are as claimed. Otherwise reverse the path.
\end{proof}

\begin{lemma}\label{lem:mirror}
In Lemma~\ref{lem:normal} one can also assume that $x(P_0)\ge\frac12\bigl(x(P_-)+x(P_+)\bigr)$.
\end{lemma}

\begin{proof}
If this is false, replace $Q$ by its image under $\rho(x,y)=(-x,y)$ and reverse the path. Since reflections are allowed, $\rho Q$ has no congruent copy in $K$. The points $\rho P_+$, $\rho P_0$, $\rho P_-$ take the roles of $P_-$, $P_0$, $P_+$. Their ranks in the reversed path are increasing, and the inequality for $x(P_0)$ is reversed.
\end{proof}

\section{Contacts and the order of visits}\label{sec:contacts}

From now on $Q$ and the path are as in Lemmas~\ref{lem:finite}--\ref{lem:mirror}. For every direction $u\ne0$ fix a vertex $A(u)$ of $Q$ at which $u\cdot x$ is maximal. It is called the \emph{contact} of $u$. For positive multiples of $(0,1)$ take $A(u)=P_0$, and for positive multiples of $(0,-1)$ take $A(u)=P_+$. In all other directions, if the maximum is attained at both ends of an edge, take the upper end. The choice depends only on the direction of $u$, and $H(u)=u\cdot A(u)$.

The \emph{right boundary} of $Q$ is the part of the boundary from $P_+$ up to $P_0$ that does not contain $P_-$. The \emph{left boundary} is the part from $P_-$ up to $P_0$ that does not contain $P_+$. A direction with positive $x$-component is a positive multiple of $(1,s)$ for one $s\in\R$. Its contact lies on the right boundary and is called the contact of slope $s$ on the \emph{right chain}. A direction with negative $x$-component is a positive multiple of $(-1,s)$. Its contact lies on the left boundary and is called the contact of slope $s$ on the \emph{left chain}. For the left chain we use local coordinates in which the sign of $x$ is reversed. Then the directions of both chains are $(1,s)$, and inner products and lengths do not change. When $s$ increases, the contact of slope $s$ moves monotonically upwards along its boundary part, from $P_\pm$ towards $P_0$.

Lemma~\ref{lem:interval} determines much of the order of visits.
\begin{itemize}
\item[(O1)] The vertices visited before $P_0$ are exactly the vertices of the left boundary other than $P_0$. All vertices of the right boundary other than $P_0$ are visited after $P_0$.
\item[(O2)] The vertices visited before $P_-$ are consecutive vertices of the left boundary directly above $P_-$ (possibly none). After $P_-$ the remaining vertices of the left boundary are visited from bottom to top, until $P_0$ is reached.
\item[(O3)] The vertices visited after $P_+$ are consecutive vertices of the right boundary directly above $P_+$ (possibly none). Between $P_0$ and $P_+$ the remaining vertices of the right boundary are visited from top to bottom.
\end{itemize}
To see (O1), let $I$ be the set of vertices visited before $P_0$. Then $I$ and $I\cup\{P_0\}$ consist of consecutive vertices, $P_-\in I$, and $P_+\notin I\cup\{P_0\}$. As $P_-$ and $P_+$ are neighbours on the boundary, $I$ has to be the left boundary without $P_0$. The same argument for the set of vertices visited before $P_-$ gives the first part of (O2). After $P_-$ every visited set consists of consecutive vertices, contains $P_-$ and does not contain $P_+$, so it can only grow at its upper end. Statement (O3) is (O2) for the reversed path.

A contact $A$ on the left chain is called \emph{outer} if $\rank(A)\le\rank(P_-)$. A contact $A$ on the right chain is called outer if $\rank(A)\ge\rank(P_+)$. By (O2) and (O3), if the contact of slope $z$ is outer, then so are all contacts of smaller slope on the same chain. This gives a first way to distinguish cases.
\begin{itemize}
\item[(S)] For a chain and a slope $z$, either the contact of slope $z$ is not outer (and then no contact of larger slope is outer), or it is outer (and then all contacts of smaller slope are outer).
\end{itemize}

For the second way, suppose that finitely many slopes $\sigma_1<\dots<\sigma_n$ are given on a chain, with contacts $A_1,\dots,A_n$. For every moment before $P_-$ is visited, the set of all indices $j$ for which $A_j$ has been visited by then is called a \emph{group} on the left chain. For every moment after $P_+$ has been visited, the set of all indices $j$ for which $A_j$ has not been visited by then is called a group on the right chain. So there is one group for each of these moments. By (O2) and (O3) every group has the form $\{i+1,\dots,j\}$ with $0\le i\le j$, and all contacts in it are outer.
\begin{itemize}
\item[(P)] Let $c<d$ be two indices on the same chain. Either no group contains $d$ without $c$, or no group contains $c$ without $d$.
\end{itemize}
On the left chain the first case occurs if $\rank(A_c)\le\rank(A_d)$ and the second if $\rank(A_d)\le\rank(A_c)$. On the right chain it is the other way round. If $A_c=A_d$, both cases hold.

\section{The combined inequality}\label{sec:ineq}

The third way to distinguish cases uses Lemma~\ref{lem:place}.
\begin{itemize}
\item[(A)] Let $M$ be an orthogonal matrix with rational entries. There is a $T\in\T$ with $\Phi_T(M)>1$ and $\Phi_T(M)\ge\Phi_J(M)$ for all $J\in\T$. This gives one case for each of the $15$ positive triples.
\end{itemize}

Suppose that in this way matrices $M_1,\dots,M_q$ and triples $T_1,\dots,T_q$ have been fixed. Let $w_k\ge0$, $d_{k,J}\ge0$, $\kappa\ge0$ and $\beta\in\R$ be rational numbers with $B:=\sum_kw_k>0$. Then
\begin{multline}\label{eq:comb}
\sum_{k=1}^{q}\Bigl[w_k\Phi_{T_k}(M_k)+\sum_{J\in\T}d_{k,J}\bigl(\Phi_{T_k}(M_k)-\Phi_J(M_k)\bigr)\Bigr]\\
+\kappa\Bigl[x(P_0)-\tfrac12\bigl(x(P_-)+x(P_+)\bigr)\Bigr]+\beta\bigl[y(P_+)-y(P_-)\bigr]>B .
\end{multline}
Indeed, $\Phi_{T_k}(M_k)>1$ and some $w_k$ is positive, the differences are nonnegative, the bracket after $\kappa$ is nonnegative by Lemma~\ref{lem:mirror}, and $y(P_+)=y(P_-)=0$.

Since $H(u)=u\cdot A(u)$, the left side of \eqref{eq:comb} is a linear form $\sum_Af_A\cdot A$ in the contacts and the points $P_-,P_0,P_+$. The vectors $f_A$ are called \emph{forces}. The total force $\sum_Af_A$ is zero: every triple contributes a multiple of $\sum_{i\in T}\lambda_iM\tp n_i=0$, the term with $\kappa$ contributes $(1-\frac12-\frac12)$ times a vector, and the term with $\beta$ contributes $(1-1)$ times a vector.

On each chain choose a finite list of slopes $\sigma_1<\dots<\sigma_n$ that contains the slope of every contact with a nonzero force. Contacts of equal slope are the same point, and their forces are added. The list may contain further slopes, whose contacts have force zero. (The list used by the certificate is specified in Section~\ref{sec:format}.) Let $A_1,\dots,A_n$ be the contacts, let $A_0=P_+$ on the right chain and $A_0=P_-$ on the left chain, and let $A_{n+1}=P_0$. In local coordinates put
\[
G_j=f_{A_0}+f_{A_1}+\dots+f_{A_j},\qquad e_j=A_j-A_{j+1}\qquad(0\le j\le n).
\]
As the total force is zero, summation by parts gives
\begin{equation}\label{eq:abel}
\sum_Af_A\cdot A=\sum_{\text{chains}}\ \sum_{j=0}^{n}G_j\cdot e_j .
\end{equation}

The point $A_j$ maximizes $(1,\sigma_j)\cdot x$ for $1\le j\le n$, $P_\pm$ have the smallest and $P_0$ has the largest $y$-coordinate. Therefore
\begin{equation}\label{eq:supp}
g_j\cdot e_j\ge0\quad\text{and}\quad g_j'\cdot e_j\ge0\qquad(0\le j\le n),
\end{equation}
where $g_j=(1,\sigma_j)$ for $j\ge1$, $g_0=(0,-1)$, $g_j'=-(1,\sigma_{j+1})$ for $j<n$, and $g_n'=(0,-1)$. Let $C_j$ be the convex cone generated by $g_j$ and $g_j'$. By \eqref{eq:supp}, $c\cdot e_j\ge0$ for all $c\in C_j$. So for any choice of $\Gt_j$ with $\Gt_j-G_j\in C_j$,
\begin{equation}\label{eq:adj}
\sum_Af_A\cdot A\ \le\ \sum_{\text{chains}}\ \sum_{j=0}^{n}\Gt_j\cdot e_j=\sum_A\ft_A\cdot A .
\end{equation}
Here $\ft$ are the forces with cumulative sums $\Gt_j$, that is, $\ft_{A_0}=\Gt_0$, $\ft_{A_j}=\Gt_j-\Gt_{j-1}$ for $1\le j\le n$, and the force at $P_0$ is chosen such that the total force is zero.

\section{Comparison with the length of the path}\label{sec:leaf}

For a vertex $W$ of $Q$ let $\ft(W)$ be the sum of the forces $\ft_A$ over all contacts $A$ (including $P_-,P_0,P_+$) that are equal to $W$. Put $Z_r=\ft(W_1)+\dots+\ft(W_r)$. Then $Z_N=0$ and
\begin{equation}\label{eq:path}
\sum_A\ft_A\cdot A=\sum_{r=1}^{N-1}Z_r\cdot(W_r-W_{r+1}).
\end{equation}

On each chain let $a$ be the number of outer contacts among $A_1,\dots,A_n$. They are $A_1,\dots,A_a$. By (O1)--(O3) there are only four kinds of $Z_r$. They are written in the local coordinates of the chain.
\begin{enumerate}
\item If $r<\rank(P_-)$, the visited contacts form a group $\{i+1,\dots,j\}$ on the left chain with $0\le i\le j\le a$, and $Z_r=\Gt_j-\Gt_i$.
\item If $\rank(P_-)\le r<\rank(P_0)$, the visited contacts are $P_-$ and $A_1,\dots,A_j$ on the left chain for some $j\ge a$, and $Z_r=\Gt_j$. If $j>a$, then $W_r$ and $W_{r+1}$ are neighbours on the left boundary.
\item If $\rank(P_0)\le r<\rank(P_+)$, the contacts that are not yet visited are $P_+$ and $A_1,\dots,A_j$ on the right chain for some $j\ge a$, and $Z_r=-\Gt_j$. If $j>a$, then $W_r$ and $W_{r+1}$ are neighbours on the right boundary.
\item If $r\ge\rank(P_+)$, the contacts that are not yet visited form a group $\{i+1,\dots,j\}$ on the right chain with $0\le i\le j\le a$, and $Z_r=-(\Gt_j-\Gt_i)$.
\end{enumerate}

For $s\in\R$ let $\omega(s)=(s,-1)$, and let $\omega(-\infty)=(-1,0)$ and $\omega(+\infty)=(1,0)$. Put $\sigma_0=-\infty$ and $\sigma_{n+1}=+\infty$. The interval $[\sigma_j,\sigma_{j+1}]$ is called the \emph{window} of the index $j$.

\begin{lemma}\label{lem:window}
Suppose that kind 2 occurs with $j>a$ or with $j=a=0$, and let $e=W_r-W_{r+1}$. Or suppose that kind 3 occurs with $j>a$ or with $j=a=0$, and let $e=W_{r+1}-W_r$. If a vector $G$ satisfies $\omega(s)\cdot G\le B\,|\omega(s)|$ for all $s\in[\sigma_j,\sigma_{j+1}]$, then $G\cdot e\le B\,|e|$.
\end{lemma}

\begin{proof}
Consider kind 2. Along the left boundary from $P_-$ up to $P_0$ the $y$-coordinate does not decrease, and $(1,s)\cdot x$ does not decrease up to the contact of slope $s$ and does not increase after it. By (O2) the vertex $W_{r+1}$ lies above $W_r$ on this boundary (if $j=a=0$, the two vertices need not be neighbours). Hence $y(e)\le0$. Let $j<n$. The contact $A_{j+1}$ has not been visited. It is not outer, so it is $W_{r+1}$ or a vertex above it. Hence $(1,\sigma_{j+1})\cdot e\le0$. Let $j\ge1$. Then $j>a$, the contact $A_j$ is $W_r$ or a vertex below it, and $W_{r+1}$ is the next vertex. Hence $(1,\sigma_j)\cdot e\ge0$. If $y(e)<0$, then $e=|y(e)|\,\omega(s)$ with $s=x(e)/|y(e)|$, and the two inequalities say that $s\in[\sigma_j,\sigma_{j+1}]$. If $y(e)=0$, then $x(e)\ge0$ if $j\ge1$, and $x(e)\le0$ if $j<n$. As $e\ne0$, either $j=0$ and $e$ is a positive multiple of $\omega(-\infty)$, or $j=n$ and $e$ is a positive multiple of $\omega(+\infty)$. In all cases $e$ is a positive multiple of some $\omega(s)$ with $s\in[\sigma_j,\sigma_{j+1}]$, and the claim follows. Kind 3 is kind 2 for the reversed path on the other chain.
\end{proof}

\paragraph{Leaves.} Suppose that finitely many cases of the types (A), (S) and (P) have been distinguished one after the other. On each chain let $lo$ be the largest slope whose contact is outer by one of the cases of type (S), and $hi$ the smallest slope whose contact is not outer by one of these cases, if there are such slopes. The list $\sigma_1<\dots<\sigma_n$ is required to contain $lo$ and $hi$. Let $k$ be the index of $lo$, or $k=0$ if $lo$ does not exist. Let $m$ be the index of $hi$ minus $1$, or $m=n$ if $hi$ does not exist. (From here to the end of Section~\ref{sec:leaf} the letter $k$ alone denotes this index. Only as a subscript in $w_k$ and $d_{k,J}$ does it number the matrices $M_1,\dots,M_q$.) Then
\[
k\le a\le m .
\]
A \emph{leaf} consists of numbers $w_k,d_{k,J},\kappa,\beta$ as in Section~\ref{sec:ineq} and vectors $\Gt_j$ such that the following conditions hold on both chains.
\begin{itemize}
\item[(L1)] $w_k\ge0$, $d_{k,J}\ge0$, $\kappa\ge0$ and $B>0$.
\item[(L2)] If $m\ge1$, then $\Gt_j-G_j\in C_j$ for $0\le j\le m$, and $\Gt_j=G_j$ for $m<j\le n$. If $m=0$, then $\Gt_j=G_j$ for all $j$.
\item[(L3)] If $m\ge1$ and $0\le i<j\le m$, then $|\Gt_j-\Gt_i|\le B$, unless $\{i+1,\dots,j\}$ cannot be a group by one of the cases of type (P).
\item[(L4)] If $m\ge1$, then $|\Gt_j|\le B$ for $k\le j\le m$.
\item[(L5)] For $m<j\le n$ if $m\ge1$, and for $0\le j\le n$ if $m=0$, the inequality $\omega(s)\cdot G_j\le B\,|\omega(s)|$ holds for all $s\in[\sigma_j,\sigma_{j+1}]$.
\end{itemize}

\begin{lemma}\label{lem:leaf}
If \textup{(L1)--(L5)} hold, there is no polygon $Q$ with a path as in Lemmas~\ref{lem:finite}--\ref{lem:mirror} that belongs to all the cases distinguished before the leaf.
\end{lemma}

\begin{proof}
Suppose there is one. By \eqref{eq:comb}, \eqref{eq:adj} and \eqref{eq:path}, $B<\sum_rZ_r\cdot(W_r-W_{r+1})$. It is enough to show that every term of this sum is at most $B\,|W_r-W_{r+1}|$, because then $B<B\ell\le B$. Consider a term of kind 1 or 4. If $i=j$ it is zero. Otherwise $m\ge a\ge j\ge1$, the set $\{i+1,\dots,j\}$ is a group, and (L3) applies. Consider a term of kind 2 or 3. Then $j\ge a\ge k$. If $m\ge1$ and $j\le m$, (L4) applies. If $m\ge1$ and $j>m$, then $j>a$, and Lemma~\ref{lem:window} applies with $G=G_j$ because of (L5). If $m=0$, then $a=0$, so $j>a$ or $j=a=0$, and Lemma~\ref{lem:window} applies again.
\end{proof}

\paragraph{Checking (L5).} The function $\omega(s)\cdot G_j/|\omega(s)|$ is the inner product of $G_j$ with a unit vector that runs through an arc of at most $180^\circ$ in the lower half-plane. Write $G_j=(x,y)$. If $|G_j|\le B$, (L5) holds. Otherwise, if $y<0$, the direction of $G_j$ is $\omega(s^*)$ with $s^*=x/(-y)$, and (L5) can hold only if $s^*$ is not in the window. If $s^*$ is not in the window, or if $y\ge0$, the maximum over the window is attained at one of its two ends, and it is enough to check the inequality there.

\section{The tree and the proof of the theorem}\label{sec:tree}

The certificate is a finite rooted tree. Every inner node distinguishes the cases of one type: a node of type (A) has $15$ children, one for each positive triple, and nodes of type (S) and (P) have two children. Every node without children is a leaf in the sense of Section~\ref{sec:leaf}, for the cases on the path from the root.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Suppose that an arc of length at most $1$ has no congruent copy in $K$. Take $Q$ and a path as in Lemmas~\ref{lem:finite}--\ref{lem:mirror}. At every inner node $Q$ belongs to at least one of the cases. Starting at the root and always moving to a child whose case applies, we arrive at a leaf all of whose cases apply. This contradicts Lemma~\ref{lem:leaf}. So $K$ contains a congruent copy of every arc of length at most $1$, and $\alpha\le\area(K)<0.243697588774$ by (S1).
\end{proof}

The proof is complete once it is known that the file described in the next section is a tree of this kind. This is the part that is checked by computer.

\section{The certificate file}\label{sec:format}

The file \texttt{certificate.txt} contains one node per line, in preorder. All entries are integers. The nodes of type (A) on the path from the root are numbered $k=0,1,2,\dots$, and the positive triples $(i,j,k')$ with $i<j<k'$ are numbered $J=0,\dots,14$ in lexicographic order.
\begin{description}
\item[\texttt{A a b g}] A node of type (A). With $D=a^2+b^2$, $p=b^2-a^2$, $q=2ab$ and $g=\pm1$ the matrix is given by $M\tp=\frac1D\begin{pmatrix}p&q\\-gq&gp\end{pmatrix}$. The children follow in the order of the positive triples.
\item[\texttt{S s k i}] A node of type (S) for the chain \texttt{s} ($0$ right, $1$ left) and the slope of the direction $M_k\tp n_i$, which has to be a direction of this chain. In the first child its contact is not outer, in the second child it is outer.
\item[\texttt{P s k1 i1 k2 i2}] A node of type (P) for the chain \texttt{s} and the contacts $c$ and $d$ of the directions $M_{k_1}\tp n_{i_1}$ and $M_{k_2}\tp n_{i_2}$. Both have to be directions of this chain, and the slope of $c$ has to be smaller than the slope of $d$. In the first child no group contains $d$ without $c$, in the second child no group contains $c$ without $d$.
\item[\texttt{L bits beta cnt (k J w)...\ n0 (x y)...\ n1 (x y)...}] A leaf. There are \texttt{cnt} entries \texttt{(k J w)}: $(-1,-1,w)$ means $\kappa=w$, $(k,-1,w)$ means $w_k=w$, and $(k,J,w)$ with $J\ge0$ means $d_{k,J}=w$. The numbers $\kappa,w_k,d_{k,J}$ and $\beta$ are given in a common unit that may differ from leaf to leaf, which is allowed because \eqref{eq:comb} is homogeneous. Then \texttt{n0} pairs for the right chain and \texttt{n1} pairs for the left chain follow. Their number is $m+1$ if $m\ge1$ and $0$ if $m=0$. The pairs are numbered $j=0,\dots,m$, and the $j$-th pair gives $\Gt_j=(x,y)\,B/2^{\texttt{bits}}$ in local coordinates; on the left chain the sign of $x$ is therefore reversed.
\end{description}

The number of pairs depends on the list of slopes on the chain. At a leaf this list consists of the following slopes, where equal slopes are counted once.
\begin{itemize}
\item[(i)] The slopes of all contacts on this chain in the directions $M_k\tp n_i$, where $i$ belongs to the triple $T_k$ or, if $J\ge0$, to the triple $J$, for every entry \texttt{(k J w)} with $k\ge0$. \emph{Entries with $w=0$ count as well.}
\item[(ii)] The slopes $lo$ and $hi$, if they exist. Other slopes of nodes of type (S) are not added.
\item[(iii)] The slopes of $c$ and $d$ for every node of type (P) on the path for which the slope of $d$ is smaller than $hi$, or for every such node if $hi$ does not exist. Other nodes of type (P) are ignored.
\end{itemize}
Contacts in the direction $(0,-1)$ are $P_+$ and contacts in the direction $(0,1)$ are $P_0$. They do not enter the list.

\section{Verification}\label{sec:check}

The certificate has $1\,235\,765$ lines: $78\,760$ nodes of type (A), $24\,579$ of type (S), $2\,603$ of type (P) and $1\,129\,823$ leaves. These numbers satisfy $1\,129\,823=1+14\cdot78\,760+24\,579+2\,603$, as they must. The package that accompanies this paper (\href{https://doi.org/10.5281/zenodo.25560179}{doi:10.5281/zenodo.25560179}) contains three programs. Each of them verifies (S1)(a)--(d), determines the positive triples, and verifies the structure of the tree and (L1)--(L5) for every leaf. It prints the exact area of the polygon, which has to be compared with (S1)(e). No inequality is checked with floating-point numbers.
\begin{itemize}
\item \texttt{check1.py} uses Python integers. It rounds the multipliers to a common unit in the safe direction: the multiplier of $T_k$ is rounded up and the multipliers of the other triples are rounded down, so that \eqref{eq:comb} remains valid with the value of $B$ that is computed from the rounded multipliers.
\item \texttt{check2.mjs} uses JavaScript \texttt{BigInt} and no rounding. It proves (L5) by constructing a vector $c\in C_j$ with $|G_j+c|\le B$.
\item \texttt{check3.py} uses Python integers and no rounding. It was written later by another session of the same AI model, which had not seen the first two programs. That session worked from the description of the proof. The rules (i)--(iii) in Section~\ref{sec:format} were missing in the description at that time, and the session inferred them from the certificate file itself.
\end{itemize}
All three programs accept the certificate. The SHA-256 values of the polygon, the certificate and the programs are listed in \texttt{SHA256SUMS.txt}, and the commands are given in \texttt{README.md}.

The following tests are not part of the proof. They were made in order to find errors.
\begin{itemize}
\item \emph{Altered certificates.} The third program was run on $131$ altered versions of this certificate and of a smaller one (deleted, duplicated or exchanged leaves, changed multipliers, exchanged children, a polygon shrunk by $0.05\%$, and others). It rejected $130$ of them. In the remaining one the alteration was smaller than the slack of the inequality, so the altered leaf was still correct.
\item \emph{Direct evaluation.} Agreement of the programs would not reveal an error in Sections~\ref{sec:contacts}--\ref{sec:leaf} that all of them share. Therefore the final inequality $\sum_Af_A\cdot A\le B\ell$ was evaluated directly, in floating-point arithmetic, for $250$ polygons and all leaves whose cases of types (S) and (P) they satisfy. These are about $21$ million pairs, with $1\,099\,735$ different leaves. After an error in the test program had been corrected, the inequality was never violated.
\item \emph{Search for counterexamples.} Several searches, made with different programs by sessions of the same AI model, found no arc that does not fit into $K$. The hardest arc that was found is a path with three edges of lengths $0.330956$, $0.328214$, $0.340830$ and turning angles $76.315^\circ$ and $87.853^\circ$ in the same sense (Figure~\ref{fig:K}, upper left). In floating-point arithmetic it still fits after $K$ is scaled by the factor $0.99997$. So $K$ cannot be shrunk by more than about $0.003\%$.
\end{itemize}

\section{Relation to earlier work}\label{sec:prior}

The proof is an extension of the method of Ethan Keller~\cite{Keller}. The following parts are taken from that paper: the reduction to a finite set of points, the properties of the shortest vertex path, the normal position with the points $P_-,P_0,P_+$, the criterion for placements by sides whose normals have a positive linear relation, the comparison of cumulative forces with the length of the path, the use of support inequalities with nonnegative multipliers, the distinction of outer contacts and of cases for their number, and the finite tree of placements. Keller points to related results of Deng~\cite{Deng} on the order of the visits and on the estimate of the length.

Alex Gu~\cite{Gu} refined this method in a proof for covers without reflections. The following parts are due to Gu: the reversal of the path in Lemma~\ref{lem:normal}, which replaces a reflection; the cumulative forces $G_j$ on the two chains with the identity~\eqref{eq:abel}, and with them the form that Keller's conditions have in (L3) and (L4), with the indices $k\le a\le m$; the form of the case distinction (S) in which each chain keeps only the slopes $lo$ and $hi$; and the adjustment of each cumulative force by the support inequalities of the two neighbouring contacts. They were taken over from Tom\'as Correia~\cite{Correia}, whose paper builds on Gu's work and contains a criterion for leaves of this form \cite[Proposition~5.1]{Correia}. The choice of the largest obstruction among several positive triples, which gives the terms with $d_{k,J}$ in \eqref{eq:comb}, is due to Correia. The certificate file has the same overall form as Correia's: a tree in preorder with lines of the types \texttt{A}, \texttt{S} and \texttt{L}, and with the same parametrization of the matrices.

New in this work are the nonagon $K$, the additional normalization in Lemma~\ref{lem:mirror} together with the term with $\kappa$, and the certificate. The nonagon was found by a numerical optimization that started from the hexagon of~\cite{Correia}; in the course of it three corners of the hexagon were cut off. After a congruence the Hausdorff distance between the two polygons is less than $0.0014$.

Version~1 of this paper listed two more points as new. This was wrong. First, the window condition (L5) is not a stronger criterion than the adjustment of forces. The vectors $\omega(s)$ with $s$ in the window generate the dual cone of $C_j$, so (L5) holds for $G_j$ if and only if there is a vector $c\in C_j$ with $|G_j+c|\le B$. This is the condition that~\cite{Gu,Correia} use for these indices, and its dual form with a variable slope is contained in \cite[Section~6]{Gu}. The only advantage of (L5) is that no adjusted vectors have to be stored. Second, the case distinction (P) was found here without knowledge of an earlier use, but the Lean certificates of phainon-commits~\cite{Phainon}, published on 2 December 2026, already distinguish cases by the order in which two contacts are visited, and exclude groups in the same way.

The programs were written for this work. The checker of~\cite{Correia} was read before the first program was written, but it was neither copied nor run. None of the authors cited here was involved in this work.

The improvement over~\cite{Correia} is $0.0002$, or about $0.08\%$. In a literature search on 23 December 2026 (arXiv, Hexagon, Zenodo, GitHub, the Palomar registry and web search) no smaller upper bound for the version with reflections was found. Numerical experiments suggest that convex polygons of a similar shape cannot do much better: the area could be reduced by a further $1$ to $3$ units in the fifth decimal place. This is an observation, not a theorem. Keller~\cite{KellerBlog} shows a candidate of similar shape with area $0.24362\ldots$ that was also found by numerical searches; no proof is known that it covers every arc. The lower bound for $\alpha$ is not improved here, and the exact value of $\alpha$ remains open.

\section{Use of AI and the role of the author}\label{sec:ai}

\paragraph{What was done by AI.} The search for the polygon, the proof, the certificate, the three programs, the tests and the text of this paper were produced by the AI system Claude Opus 5.6 (Anthropic), used through Claude Code on 22 and 23 December 2026. A session is a separate conversation with the AI system; it knows the work of other sessions only from files and messages. One session found the polygon and wrote the proof, the certificate and the first two programs. A separate session derived the proof again, wrote the third program without having seen the first two, and tried to refute the result. A third session coordinated the work, repeated the check of the certificate, translated the messages of the third program into English and wrote this text. Before version~2 a further session, which had not taken part in the earlier work, first read the paper alone, checked all leaves with a fourth program that it wrote from the paper only, and compared the statements about earlier work with the sources. It found no error in the proof, and the errors in the text that it found are corrected in this version.

\paragraph{What was done by the author.} The author initiated the project of attacking open problems with AI, chose this problem from several candidates proposed by the AI system, started the research session and the verification session on a personal computer (the instructions for both were written by the AI system), required that a result be verified by a separate session before publication, and decided to publish it. After version~1 had been published, the author decided to have the paper checked by a further session, which led to version~2.

\paragraph{Limits.} The author has no mathematical training beyond school level and did not check the mathematical argument personally. The claim that the theorem is correct rests on the written proof and on the programs, which anyone can read and run. The proof and its verification were produced by the same AI model, so errors that this model tends to overlook could have remained undetected. No mathematician has reviewed the paper so far. Comments and corrections are welcome. Questions about the mathematics will be answered with the help of an AI system.

An AI system cannot take responsibility for a publication and is therefore not listed as an author.


\begin{thebibliography}{99}
\bibitem{Bijwe} P. Bijwe, \emph{Moser's convex worm problem ($\alpha\le0.24613402$)}, GitHub repository, 17 December 2026. \url{https://github.com/pranavbijwe/moser-worm-record}.
\bibitem{Correia} T. Correia, \emph{Two rational hexagons for Moser's worm problem: upper bounds 0.243900 and 0.24849}, preprint, version 1.0, 19 December 2026. \href{https://doi.org/10.5281/zenodo.25421571}{doi:10.5281/zenodo.25421571}.
\bibitem{Cutler} D. O. H. Cutler, \emph{Moser's worm constant is at least 0.244450}, preprint, version 1, 22 December 2026. \href{https://hexagonmath.org/2612.06216v1}{hexagon:2612.06216v1}.
\bibitem{Deng} Z. Deng, \emph{Balanced support calibrations for Moser's worm problem: exact certificate and bound of triangular cover}, preprint, 4 September 2026. \href{https://arxiv.org/abs/2609.04591}{arXiv:2609.04591}.
\bibitem{Efe} E. Efe, \emph{Moser's worm problem with reflections: a lower bound of 0.2397}, preprint, version 1, 28 October 2026. \href{https://doi.org/10.5281/zenodo.23712837}{doi:10.5281/zenodo.23712837}.
\bibitem{Gu} A. Gu, \emph{A direct quadrilateral cover for Moser's worm problem}, proof notes in a GitHub repository, 14 December 2026. \href{https://github.com/fireflySentinel-experiments/optimization-constants-llm-experiment/blob/a7dcaf1d16d13f4e0deb49af73783658c23d49c4/moser-worm-cover/PROOF.md}{moser-worm-cover/PROOF.md, commit a7dcaf1}.
\bibitem{Keller} E. Keller, \emph{Improved bounds for universal convex covers of unit arcs}, preprint, 18 September 2026. \href{https://arxiv.org/abs/2609.21968}{arXiv:2609.21968}.
\bibitem{KellerBlog} E. Keller, \emph{AI tackles a 60-year-old math problem}, blog post, 4 November 2026. \url{https://ethankeller.ai/blog/ai-tackles-a-60-year-old-math-problem}.
\bibitem{KPS} T. Khandhawit, D. Pagonakis, S. Sriswasdi, \emph{Lower bound for convex hull area and universal cover problems}, International Journal of Computational Geometry \& Applications 23 (2013), no.~3, 197--212. \href{https://arxiv.org/abs/1101.5638}{arXiv:1101.5638}.
\bibitem{Moser} L. Moser, \emph{Poorly formulated unsolved problems of combinatorial geometry}, mimeographed list, 1966. Cited after~\cite{Keller}.
\bibitem{AGPM} Neo.K (EveMissLab), \emph{AGPM: Algebraic-Geometric Proof Methodology}, folder \texttt{moser-record}, GitHub repository, 10 December 2026. \url{https://github.com/EveMissLab/AGPM}.
\bibitem{NPL} R. Norwood, G. Poole, M. Laidacker, \emph{The worm problem of Leo Moser}, Discrete \& Computational Geometry 7 (1992), 153--162.
\bibitem{PW} C. Panraksa, W. Wichiramala, \emph{Wetzel's sector covers unit arcs}, Periodica Mathematica Hungarica 82 (2021), no.~2, 213--222. \href{https://arxiv.org/abs/1907.07351}{arXiv:1907.07351}.
\bibitem{Phainon} phainon-commits, \emph{A Lean~4 certified rational quadrilateral cover for Moser's worm problem}, GitHub repository, 2 December 2026, last changed on 4 December 2026. \url{https://github.com/phainon-commits/moser-worm-02457}.
\bibitem{RenZheng} F. Ren, S. Zheng, \emph{A zero-float computer-assisted lower bound of 0.24 for Moser's convex worm problem}, preprint, version 1.1.2, 17 December 2026. \href{https://doi.org/10.5281/zenodo.25318279}{doi:10.5281/zenodo.25318279}.
\end{thebibliography}
\end{document}